\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,tikz}
\colorlet{accent}{teal!85!black}
\colorlet{warm}{orange!85!black}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{major}{Theorem}

\usepackage{booktabs}
\newcommand{\M}{\mathcal M}

\newcommand{\PP}{\mathcal P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Prb}{\mathop{\rm Prob}}
\newcommand{\len}{\operatorname{Len}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Conn}{\operatorname{Conn}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\reach}{\operatorname{reach}}
\newcommand{\EE}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ar}{\mathcal A}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}

\title{Arithmetic Tensor Geometry and\\ Ropelength-Filtered Knot Spaces\\[5pt]
\large Merge Entropy and the Geometry of Ideal Knots}
\author{Makoto Ozawa\\[2pt]\small Komazawa University}
\date{\small Working draft \quad 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
How much information about a length-minimizing knot survives when extra rope is allowed? We integrate the Shannon entropy of the component partitions induced on the ideal stratum by increasing the length budget. A quantitative thick-isotopy estimate gives an integrable bound at zero slack, even for infinitely many ideal components. The integral admits a unique maximizing probability law on the space of components. Its maximum vanishes exactly for a connected ideal stratum. We give a finite-tree recursion, a truncation bound and a stability estimate. For any finite sample, the integrand is the optimal logarithmic rank per copy for integral approximations of its component matrix with simultaneous norm and divisibility errors. The dyadic extension is conditional on a two-point estimate from arithmetic tensor geometry. We also give a $C^{1,1}$ realization of finite lattice tests preserving both closure lengths across the family and the Boolean tensor.
\end{abstract}

\section{Introduction}
Let $m$ be the minimum length of a knot of type $K$ with thickness at least one. Suppose two minimizers can be connected for the first time, in the sense of connected components, at length $m+b$. Give them equal probabilities. Before slack $b$ their component label carries one bit. From $b$ onward it carries none. The area under this entropy curve is exactly $b$. For many minimizers the same measurement records both the sizes of the merging groups and their barrier heights.

We use the merge ultrametric of \cite{RF}. Write $X=\Conn(I(K))$ for the space of connected components of the ideal stratum and $\PP_t$ for its partition into closed balls of radius $t$. For a Borel probability $\nu$ on $X$ set
\[
 \EE_X(\nu)=\int_0^\infty H_\nu(\PP_t)\dd t,\qquad
 \M(K)=\sup_{\nu\in\Prb(X)}\EE_X(\nu).
\]
All logarithms are to base two. Thickness fixes the unit of length. Entropy is measured in bits and its integral in bits times units of length.

\paragraph{Results.}
Theorem~\ref{geom} bounds the number of ideal classes still separated at small positive slack. Theorem~\ref{max} establishes existence, uniqueness and full support of the maximizing law on $X$. Theorem~\ref{tree} computes it recursively and gives an error estimate for finite truncations. Theorem~\ref{oper} identifies the resulting invariant with a supremum over finite arithmetic experiments. Section~\ref{smooth} treats a different tensor, the scalar outcome of closing three independently chosen tangles.

\paragraph{Precedents and scope.}
On finite trees the integral is an established weighted entropy. Its branch formula is the phylogenetic Shannon index of Allen, Kon and Bar-Yam \cite{AKB}, with branch lengths measured in slack. Compare Sattath's ultrametric entropy \cite{Sat} and the nested entropy and choice formulas of Mertikopoulos and Sandholm \cite{MS}. We include the finite variational calculation to identify its scale and its extension to compact merge spaces. The geometric issue is uniform control of the unresolved part near zero. The interpolation argument adapts \cite[Section~4]{Metric} and is included in full. The finite matrix arguments are drawn from \cite{Lattice}. The interpretation via integral matrices requires no planar spectral hypothesis.

The invariant measures the merging of distinct ideal components. It ignores motion within a component. We do not prove that any specific knot has disconnected ideal stratum. We also separate the number of independent trials from the length of a single knot. No assertion about exponential counts of lattice polygons follows.

\section{The geometric input}\label{geometry}
\subsection{Conventions and component spaces}
Fix a tame unoriented knot type $K$ in oriented Euclidean three-space. Use constant-speed $C^{1,1}$ embeddings of $\R/\Z$, modulo orientation-preserving Euclidean isometries and rotations and reflections of the source. Use the quotient $C^1$ topology. The reach is the supremal radius within which nearest points are unique. In the thickness convention of \cite{CKS,RF} put
\[
 Y_L(K)=\{[x]:[x]_{\rm knot}=K,\ \reach(x)\ge1,\ \len(x)\le L\},
 \]
\[
 m=m_K=\operatorname{Rop}(K),\quad I(K)=Y_m(K).
\]
Scaling identifies this minimum with minimum ropelength. Existence and regularity are as in \cite{CKS}. Each $Y_L(K)$ is compact \cite[Theorem~6.5]{RF}.

For $x,y$ of type $K$ let $\mu(x,y)$ be the infimum of levels in which they belong to a common connected component, and let $\mu^p$ use paths. We use the following inputs of \cite[Theorems~6.12, 6.18, 6.20 and Corollaries~6.22--6.23]{RF}.
\begin{itemize}
\item The two infima are finite and equal. The connected threshold is attained. We do not assume path attainment.
\item At every positive relaxation of a fixed sublevel only finitely many components, connected or path, meet the original sublevel. At some finite level the entire original sublevel lies in one path component.
\item For each $\eta>0$ sufficiently $C^1$-close points of $Y_L(K)$ are path connected in $Y_{L+\eta}(K)$.
\end{itemize}
On $X=\Conn(I(K))$ the formula
\[
 d(A,B)=\mu(x,y)-m,\qquad x\in A,\ y\in B
\]
defines an ultrametric. Indeed, taking a maximum of two budgets gives the strong triangle inequality by concatenating connected sets. This also gives independence of representatives. Attainment gives separation. The projection $\pi:I(K)\to X$ is continuous by the last input above. Its image is compact, and the metric topology is the quotient topology. Put $D=\diam X$. At $t>0$ the partition $\PP_t$ into closed $t$-balls is finite and clopen. Its pullback to $I(K)$ is exactly the partition induced by $\Conn(Y_{m+t}(K))$.

\subsection{The two linear quotients}
Write $\Q[S]$ for the vector space with basis $S$ and only finite sums. For $Y=Y_L(K)$ set
\[
 B_L^c=\Q[\Conn(Y)],\qquad B_L^p=H_0(Y;\Q)=\Q[\pi_0^{\rm path}(Y)].
\]
Each is the quotient of $\Q[Y]$ by the span of differences of points in the corresponding class. In fact the kernel consists of vectors whose coefficients sum to zero separately on each class. There is a surjection $B_L^p\to B_L^c$. With all types included by disjoint union, both direct limits are $\Q[\mathcal K]$ for the set $\mathcal K$ of knot types, by finite-level merging within each type. These quotients retain the global component relation.

For finitely many inputs $x_1,\ldots,x_N$ with lengths at most $L$, form $D_L^\bullet$ by recording the class of each as a standard basis column, omitting unused rows. Its rank counts occupied classes. For two inputs of type $K$, writing $L_0=\max_i\len(x_i)$, we have
\[
 \mu(x_1,x_2)=\min\{L\ge L_0:\rk D_L^c=1\}
             =\inf\{L\ge L_0:\rk D_L^p=1\}.
\]
For a finite list the two partitions can therefore differ only at finitely many pairwise thresholds. On ideal inputs and at every $t>0$ the connected partition is recovered from path partitions at sufficiently small right relaxations. Indeed, there are only finitely many connected classes at $t$, and their pairwise distances exceed $t$. Attainment by paths at the exact level is unnecessary.

\section{Control at small slack}
We prove the quantitative estimate that will control the integral. It applies even when there is no a priori bound on the number of components at the minimum.

\begin{major}[Small-slack bound]\label{geom}
With absolute constants $C,C_0$ and $0<t\le m/36$,
\[
 \log |\PP_t|\le C m^{3/2}t^{-1/2},\qquad
 \int_0^t\log|\PP_s|\dd s\le C_0 m^{3/2}\sqrt t .
\]
The same bounds hold for the number of path components meeting $I(K)$ at each positive slack.
\end{major}

\begin{lemma}[Chord comparison]\label{chord}
For a unit-speed closed curve of reach at least one, a pair at intrinsic distance at least $r$, $0<r\le\pi$, has chord length at least $2\sin(r/2)$.
\end{lemma}
\begin{proof}
Use the thickness formula of \cite[Lemmas~1--2]{CKS}: the curvature is bounded by one almost everywhere and every chord normal to both end tangents has length at least two. Minimize chord length on the compact set of pairs under consideration. At distance exactly $r$ the tangent vectors on a minimizing arc have angular separation at most the difference of their arclength parameters. Integrating their scalar products bounds the squared chord below by
$\int_0^r\int_0^r\cos(u-v)\dd u\dd v=4\sin^2(r/2)$.
At distance strictly larger than $r$ the pair is interior, even at antipodal parameters. Differentiating squared chord length gives normality at both ends.
\end{proof}

\begin{lemma}[Linear relaxation on the ideal layer]\label{relax}
Let $x,y$ be unit-speed representatives on $\R/m\Z$ of two ideal configurations with $\|x-y\|_\infty\le\eps\le 1/144$. They are joined by a path in $Y_{(1+4\eps)m}(K)$.
\end{lemma}
\begin{proof}
For $\eps>0$, Taylor's estimate for $f=y-x$ with $\operatorname{Lip}(f')\le2$ and step $\sqrt\eps$ gives $\|f'\|_\infty\le3\sqrt\eps$. Put $z=(1-a)x+ay$, $0\le a\le1$. Then $3/4\le |z'|\le1$, $\operatorname{Lip}(z')\le1$ and $\len(z)\le m$. For a shorter parameter separation $h\le1$ the chord is at least $3h/4-h^2/2$. For $h\ge1$ it is at least $2\sin(1/2)-2\eps$ by Lemma~\ref{chord}. Thus $z$ is embedded. Almost everywhere
\[
 \kappa_z\le\frac{1}{|z'|^2}
 =1+\frac{a(1-a)|x'-y'|^2}{|z'|^2}\le1+4\eps .
\]
Close each arc of a doubly normal chord by that chord. The two exterior angles are $\pi/2$ each, so Fenchel's theorem gives total curvature at least $\pi$ along each arc. Both arcs have length at least $r=\pi/(1+4\eps)$, hence also parameter length at least $r$. Apply Lemma~\ref{chord} to $x$ at the same parameters. Half the chord length for $z$ is at least
\[
 \sin(r/2)-\eps\ge 1-2\pi^2\eps^2-\eps
 \ge 1-2\eps\ge(1+4\eps)^{-1}.
\]
The thickness formula now gives $\reach(z)\ge(1+4\eps)^{-1}$. Dilate $x$ by the factor $1+4\eps$, follow the dilated interpolation, and contract to $y$. Constant-speed reparametrization varies continuously in $C^1$ since the speed stays bounded away from zero. The case $\eps=0$ is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geom}]
Take $\eps=t/(4m)$ and one unit-speed representative of each ideal configuration, with the initial point translated to zero. Sample at $j h$, $0\le j\le J$, with $J=\lceil 2m/\sqrt\eps\rceil$, $h=m/J$. Round positions to the nearest point of $(\eps/8)\Z^3$. Two curves with the same record differ at the nodes by at most $\sqrt3\eps/8$. On each interval each differs from its linear interpolant by at most $h^2/8$, by the integral remainder bound for second derivative at most one. Thus their uniform distance is less than $\eps$, and Lemma~\ref{relax} joins them at slack $t$.

The first symbol is fixed and there are $O(\eps^{-3/2})$ choices for the next. Each subsequent position, before rounding, has second difference of norm at most $h^2$ by the Lipschitz tangent bound. Rounding adds at most $\sqrt3\eps/4$ to this bound. Given two rounded positions there are consequently at most an absolute constant of choices for the next. The logarithm of the record count is $O(J+\log(1/\eps))=O(m/\sqrt\eps)$, since $m\ge2\pi$. Each record belongs to a single path class at slack $t$. Integrating the bound proves the second assertion.
\end{proof}

\section{Integrated entropy of ideal components}
For the next two sections let $(X,d)$ be any nonempty compact ultrametric space. Write $D=\diam X$, $N(t)=|\PP_t|$ and suppose
\begin{equation}\label{int}
 J_X=\int_0^D\log N(t)\dd t<\infty,\qquad
 R_X(u)=\int_0^u\log N(t)\dd t .
\end{equation}
For $t\ge D$ the partition is trivial. We integrate only over positive radii and use $0\log 0=0$. Write
\[
 H_\nu(t)=-\sum_{A\in\PP_t}\nu(A)\log\nu(A),\qquad
 \M(X)=\sup_{\nu\in\Prb(X)}\EE_X(\nu).
\]
Thus $\M(K)$ means $\M(X)$ for the ideal component space. A law on the ideal stratum enters only through its pushforward. Every law on $X$ has a lift: approximate it by finite atomic laws, lift the atoms, and use weak compactness of probabilities on $I(K)$ and continuity of $\pi$.

\begin{major}[The maximizing law]\label{max}
The functional $\EE_X$ is weakly continuous and strictly concave on $\Prb(X)$. Its maximum is attained by a unique law $\nu_*$ with full support on $X$. Moreover,
\[
 D\le \M(X)\le J_X,\qquad
 \M(K)=0\quad\Longleftrightarrow\quad I(K)\text{ is connected}.
\]
Uniqueness on the component space need not give uniqueness of a lift. For a uniform pair $x,y\in I(K)$ the integral for its projected law is $\mu(x,y)-m$.
\end{major}
\begin{proof}
For each $t>0$ the partition is clopen and finite, so $H_\nu(t)$ is continuous in $\nu$. It is nonincreasing in $t$ and dominated by $\log N(t)$. Apply dominated convergence. Distinct laws differ on some finite ball partition, since these partitions at radii tending to zero approximate continuous functions uniformly by step functions. The laws differ on every finer partition. Strict concavity of finite Shannon entropy on a positive interval therefore gives strict concavity of the integral. Compactness gives the unique maximizer.

If a nonempty clopen ball of positive radius $r$ has zero mass, mix the maximizing law with a point mass in that ball, of weight $s\in(0,1)$. Below $r$ the supports on the partition are disjoint, giving entropy $(1-s)H_{\nu_*}(t)+H_2(s)$, where $H_2(s)=H(s,1-s)$. Elsewhere concavity gives at least $(1-s)H_{\nu_*}(t)$. The gain is at least $rH_2(s)-s\M(X)>0$ for small $s$, a contradiction.

A uniform pair contributes one bit below its distance and zero afterwards. Apply this to a diametral pair. The upper bound follows from $H_\nu(t)\le\log N(t)$. Finally $D=0$ exactly when there is just one component. If so $J_X=0$ as well.
\end{proof}

\paragraph{Topological meaning.}
An isometry of the merge space preserves $\nu_*$ by uniqueness. Ambient reflection transports the entire filtration to that of the mirror knot, so $\M(K^*)=\M(K)$. The unknot has $\M(U)=0$ by the equality case of the length bound $2\pi$ and the round circle. A connected continuum of minimizers also has zero value. The invariant concerns barriers between components and cannot count configurations within one component.

\paragraph{Paths and connected components.}
On $I(K)$, every positive-slack path partition is finite and relatively clopen by \cite[Theorem~6.18]{RF}. For any $0<s<t$ the connected partition at $s$ refines the path partition at $t$, which refines the connected partition at $t$. Hence their entropy functions for any lifted law agree except possibly at discontinuities of the connected entropy profile. These are at most countable. Thus the integral is exactly the same for paths and connected components, even if path attainment fails.

\section{Tree calculation, approximation and stability}
\subsection{A recursion on balls}
If $X$ is not a singleton, its diameter $D$ is positive. Its children are the equivalence classes for $d(x,y)<D$. They form a finite clopen partition by compactness, and each has diameter strictly smaller than $D$. Iterate this rule inside each nonsingleton child. Write $h_v$ for the diameter of a node $v$. There are only finitely many splits above any positive cutoff $u$: all are visible in the finite quotient by $\PP_u$. Thus the heights along any infinite branch tend to zero.

For a finite tree let $p_v$ be the probability of the leaves below $v$. By integrating over the lifetime of each nonroot node, and alternatively by the entropy chain rule, we get
\begin{equation}\label{branch}
 \EE_X(\nu)=
 -\sum_{v\ne {\rm root}}(h_{{\rm par}(v)}-h_v)p_v\log p_v
 =\sum_{v\ {\rm internal}} h_v p_v
 H\big((p_w/p_v)_{w\ {\rm child\ of}\ v}\big).
\end{equation}
Leaves have height zero and a zero-mass node contributes zero. In particular the first sum is the branch-length formula of \cite{AKB}. The second weights the entropy lost at each merger by the slack at which the merger occurs.

\begin{major}[Calculation and error control]\label{tree}
If $v$ is a singleton put $M_v=0$. Otherwise, writing $M_v=\M(v)$ for the subspace value, we have
\[
 \boxed{\quad M_v=h_v\log\sum_{w\ {\rm child\ of}\ v}2^{M_w/h_v},
 \qquad \nu_*(w\mid v)=2^{(M_w-M_v)/h_v}.\quad}
\]
For $u>0$, let $X_u$ consist of one point per ball in $\PP_u$, with inherited distances. Then
\[
 0\le\M(X)-\M(X_u)\le R_X(u).
\]
For ideal components the error is at most $C_0m^{3/2}\sqrt u$ for $0<u\le m/36$.
\end{major}
\begin{proof}
Below $h_v$ the child label is known from the observed ball. The chain rule for a law on $v$ with child probabilities $q_w$ and conditional laws $\nu_w$ gives
\[
 \EE_v=h_v H(q)+\sum_w q_w\EE_w(\nu_w).
\]
Each child satisfies \eqref{int} by restriction. Optimize its law first. With $Z=\sum_w2^{M_w/h_v}$ and $q_w^*=2^{M_w/h_v}/Z$, the remaining objective is
$h_v\log Z-h_v\sum_w q_w\log(q_w/q_w^*)$.
Nonnegativity of relative entropy gives the formulas, including consistency of the optimal conditional laws. This proof applies directly at each node of an infinite tree.

Moving each ball's mass to its selected point leaves every coarser partition unchanged. Below $u$ the possible loss is bounded by $R_X(u)$. Conversely every law on $X_u$ is supported on $X$. Apply Theorem~\ref{geom} for the last claim.
\end{proof}

\paragraph{A three-component calculation.}
Take $d(x,y)=a$ and $d(x,z)=d(y,z)=b$ with $0<a<b$. These are abstract data, with no claim of realization by a particular ideal knot. The uniform law gives
\[
 a\log3+(b-a)H_2(1/3).
\]
The pair subtree has value $a$. Consequently
\[
 \M(X)=b\log(1+2^{a/b}),\qquad
 \nu_*(z)=\frac1{1+2^{a/b}},\qquad
 \nu_*(x)=\nu_*(y)=\frac{1-\nu_*(z)}2 .
\]
The isolated leaf receives more than a third of the mass. Maximizing the integrated entropy differs from simply counting leaves.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,thick]
\draw[->](-.7,0)--(-.7,3.1)node[above]{\small slack};
\foreach \h/\v in {1/a,2.6/b}{\draw[gray,dashed](-.7,\h)node[left]{$\v$}--(3.4,\h);}
\draw[accent,very thick](0,0)node[below]{$x$}--(0,1)--(1.4,1)--(1.4,0)node[below]{$y$};
\draw[accent,very thick](.7,1)--(.7,2.6)--(3,2.6)--(3,0)node[below]{$z$};
\foreach \x/\y in {.7/1,1.85/2.6}{\fill[warm](\x,\y)circle(2.5pt);}
\begin{scope}[shift={(6,0)}]
\fill[accent!14](0,0)rectangle(1.8,2.53);
\fill[warm!14](1.8,0)rectangle(4.68,1.47);
\draw[->](0,0)--(5.65,0)node[right]{$t$};
\draw[->](0,0)--(0,3.1)node[above]{$H_\nu(t)$};
\draw[accent,very thick](0,2.53)node[left]{$\log 3$}--(1.8,2.53);
\draw[warm,very thick](1.8,1.47)--(4.68,1.47);
\draw[dashed,gray](1.8,0)--(1.8,2.53) (4.68,0)--(4.68,1.47);
\node at (3.25,.72){$H_2(1/3)$};
\foreach \x/\v in {1.8/a,4.68/b}{\node[below] at (\x,0){$\v$};}
\fill[warm](1.8,1.47)circle(2pt);\fill(4.68,0)circle(2pt);
\end{scope}
\end{tikzpicture}
\caption{The merge tree and the entropy of the uniform law. The shaded area is its integral. At each threshold the connected partition has already merged.}
\end{figure}

\subsection{A constant potential and a variational test}
For $\lambda\in\Prb(X)$ define
\[
 U_\lambda(x)=\int_0^\infty-\log\lambda(\overline B(x,t))\dd t
\]
with $-\log0=+\infty$. The integrand is nonnegative and measurable. In fact ball mass is the integral of $\ind_{d(x,y)\le t}$ against $\lambda(y)$.
\begin{prop}\label{potential}
The maximizing law satisfies $U_{\nu_*}(x)=\M(X)$ at every point. Moreover
\[
 \M(X)=\min_{\lambda\in\Prb(X)}\sup_{x\in X} U_\lambda(x).
\]
\end{prop}
\begin{proof}
Follow the nested nodes containing $x$. In the integral each split from $v$ to $w$ adds the term $-\log\nu_*(w\mid v)$ for all radii below $h_v$, up to immaterial endpoints. Tonelli's theorem and Theorem~\ref{tree} give contributions $M_v-M_w$. They telescope to $\M(X)$, because at a leaf the remainder is zero and along an infinite branch $M_v\le R_X(h_v)\to0$. For any $\lambda$, integrate $U_\lambda$ against $\nu_*$. On each partition the cross entropy is at least $H_{\nu_*}(t)$ by nonnegativity of relative entropy, including the infinite case. The supremum is at least this average, and $\nu_*$ attains the bound.
\end{proof}

\subsection{Stability for approximate merge distances}
\begin{prop}\label{stab}
Let $X,Y$ satisfy \eqref{int}. If a correspondence between them has distortion at most $\delta$, then
\[
 -R_Y(\delta)\le \M(X)-\M(Y)\le R_X(\delta).
\]
Here a correspondence hits both spaces and distortion bounds the absolute difference of distances for all pairs of matched points.
\end{prop}
\begin{proof}
Take a finitely supported law on $X$ and match each atom to a point of $Y$. Whenever two images lie in a common closed $t$-ball the originals lie in a common closed $(t+\delta)$-ball. Hence $H_X(t+\delta)\le H_Y(t)$ for these two laws. Integrate, bound the missing interval by $R_X(\delta)$ and use Theorem~\ref{tree} to approximate the optimum by finite laws. Interchange the spaces.
\end{proof}
For $N$ matched labels this gives the error $\delta\log N$. For ideal component spaces with uniformly bounded minimum length it gives an $O(\sqrt\delta)$ bound at small distortion. An application to sampled geometric data requires a bound on coverage as well as on the measured distances. A list of pairwise estimates alone gives no certificate of coverage.

\section{Finite experiments and arithmetic rank}
\subsection{Which approximation is being measured?}
Let $A$ have $N$ columns, each a standard basis vector, and let $p_i$ be the fraction of columns equal to $e_i$. Drop unused rows. The tensor power here means the Kronecker product of matrices. Consider
\[
 A^{\otimes n}=Z_n+G_n+E_n,\quad
 Z_n\in 2^{-b_n}\Z^{\,\mathrm{rows}\times\mathrm{cols}},\quad
 G_n\in 2^{q_n}\Z^{\,\mathrm{rows}\times\mathrm{cols}},\quad
 \eta_n=\frac{\|E_n\|_F^2}{N^n}\longrightarrow0 .
\]
Here the dimensions are those of the target, $b_n\ge0$ and $q_n\ge1$ are integers with $b_n/q_n\to0$. The norm is Frobenius. Define
\[
 \ar_{\rm dy}(A)=\inf\liminf_{n\to\infty}\frac{\log\rk Z_n}{n},
 \qquad \ar_{\Z}(A)=\inf_{b_n=0}\liminf_{n\to\infty}\frac{\log\rk Z_n}{n},
\]
where the infima run over these approximations. Ranks are over $\Q$. Eventually $Z_n\ne0$, since each target column has distance at least one from every even integral vector.

\paragraph{Two-point hypothesis.}
For the dyadic converse only, we assume the following consequence of the arithmetic tensor estimates in \cite[Theorem~1.1 and Corollary~1.2]{ATG}, as used in \cite[Section~8]{Lattice}. For the target $I_2^{\otimes j}$ with the errors above and $j\to\infty$, one has $\log\rk Z_j\ge j-o(j)$. This also applies to increasing subsequences by filling missing indices with exact matrices.

\begin{lemma}\label{coding}
For every such matrix $\ar_\Z(A)=H(p)$. Under the two-point hypothesis $\ar_{\rm dy}(A)=H(p)$ as well.
\end{lemma}
\begin{proof}
A uniformly sampled column of the power has row label $w$ with probability $p_w=\prod_{j=1}^np_{w_j}$. Write $H=H(p)$ and take
\[
 T_n=\{w:|{-}n^{-1}\log p_w-H|\le n^{-1/4}\}.
\]
Its probability tends to one by Chebyshev's inequality applied to the average of independent copies of $-\log p_i$ with law $p$. Keeping just these rows and zeroing the others incurs relative squared error $1-p(T_n)$ and rank at most $2^{n(H+n^{-1/4})}$. Take $G_n=0$.

For the reverse bound, let $e_w$ be the mean squared norm of the error columns with target label $w$. Then $\sum p_we_w=\eta_n$. Discard words outside $T_n$ and those with $e_w>\tau_n=\sqrt{\eta_n}+1/n$. The discarded probability is at most $1-p(T_n)+\eta_n/\tau_n=o(1)$. The remaining number of labels satisfies
\[
 u_n\ge(1-o(1))2^{n(H-n^{-1/4})}.
\]
For each remaining label take a column with squared error at most $\tau_n$ and restrict to the corresponding rows. In matching order the target is $I_{u_n}$. If $b_n=0$, each selected error vector is integral and eventually has norm below one, hence vanishes. The resulting minor of $Z_n$ is the identity modulo two, so its determinant is odd.

For dyadic entries and $H>0$, keep the first $2^{j_n}$ pairs, where $j_n=\lfloor\log u_n\rfloor$. The relative squared error is at most $\tau_n$ and $j_n/n\to H$. A failure of the claimed rate gives a violating subsequence with strictly increasing $j_n$, contradicting the two-point hypothesis. For $H=0$ eventual nonvanishing suffices.
\end{proof}

\subsection{An operational formula for the ideal stratum}
For an ordered list $\mathbf x$ of ideal knots, repetitions allowed, denote its empirical law on $X$ by $\widehat\nu_{\mathbf x}$. Define
\[
 J^\bullet(\mathbf x)=\int_0^\infty \ar_\Z(D^\bullet_{m+t}(\mathbf x))\dd t,\qquad \bullet=c,p .
\]
The arithmetic limit is taken separately at each fixed level and for a fixed list. The integral does not impose a common approximant at all levels.

\begin{major}[Finite experiments]\label{oper}
For every list,
\[
 J^p(\mathbf x)=J^c(\mathbf x)=\EE_X(\widehat\nu_{\mathbf x}),\qquad
 \M(K)=\sup_{N\ge1}\ \sup_{\mathbf x\in I(K)^N} J^c(\mathbf x).
\]
For independent samples of size $N$ from any fixed lift of $\nu$, the measured integral converges almost surely to $\EE_X(\nu)$. For $u>0$ the bias satisfies
\[
 0\le\EE_X(\nu)-\mathbb E J^c(\mathbf x)
 \le R_X(u)+D\log\left(1+\frac{N(u)-1}{N}\right).
\]
The same statements hold for $\ar_{\rm dy}$ under the two-point hypothesis.
\end{major}
\begin{proof}
Apply Lemma~\ref{coding} to the connected partition. The path partition can differ on the list only at finitely many levels. Rational finite laws are weakly dense and lift to lists, so Theorem~\ref{max} gives the supremum. Almost sure convergence follows from the strong law on a countable dense subset of the continuous functions on the compact metric space $X$, and weak continuity.

At fixed slack, let $p$ and $\hat p$ be the true and empirical cell probabilities, omitting null cells. The entropy bias is the expected relative entropy, since $\mathbb E\hat p_i=p_i$. Twice using concavity of the logarithm gives
\[
 0\le\mathbb E\sum_i\hat p_i\log(\hat p_i/p_i)
 \le\log\mathbb E\sum_i\hat p_i^2/p_i
 =\log(1+(s-1)/N),
\]
where $s$ is the number of positive cells and the equality uses the binomial variance. For $t\ge u$ use $s\le N(u)$, and below $u$ use $\log N(t)$. Integrate to obtain the assertion.
\end{proof}

For $D>0$, choosing $u$ of order $m^3/(\log N)^2$ with a sufficiently large absolute factor makes $N(u)\le\sqrt N$ for large $N$, by Theorem~\ref{geom}. Thus the bias is $O(m^3/\log N+D/\sqrt N)$. Sampling estimates the entropy of the chosen law. It estimates the maximum by this argument only when the law projects to the optimizer.

\paragraph{A pair at a barrier.}
For a uniform pair the connected rate changes from one to zero at $L=\mu$. The path rate may still equal one at that level. The integral recovers the same barrier in either convention. More generally, the decrease between two levels is the conditional entropy of the earlier label given the later label, since the later label is a function of the earlier one.

\section{Equal-length experiments with thick tangles}\label{smooth}
We now change the observable. A closure test records whether the knot is trivial. Its inputs can be chosen independently in three disjoint boxes. The resulting array has three input indices and scalar entries. The matrices of the preceding section record components and have a separate output index. In particular, changing a scalar test into a component experiment requires additional geometric data.

\begin{prop}[Equal length and exact thickness]\label{round}
For three finite nonempty integer lists $(a_i),(b_j),(c_l)$ there are three families of $C^{1,1}$ tangles with fixed end collars and a fixed exterior closure such that all closures have reach one and a common length. Their unknot tensor is
\[
 T_{ijl}=\ind_{\{a_i+b_j+c_l=0\}}.
\]
The common length is $O(1+\max|a_i|+\max|b_j|+\max|c_l|)$.
\end{prop}
\begin{proof}
Use the two-strand lattice construction of \cite[Section~4]{Lattice}. For clarity take transverse points $p=(-1,0)$ and $q=(1,0)$. In seven axial steps per strand interleave the following transverse moves at the indicated integral times:
\[
\begin{array}{c|ccc}
 \text{time}&1&3&5\\ \hline
 p\text{ strand}&p\to(-1,1)&(-1,1)\to(1,1)&(1,1)\to q\\
 \text{time}&2&4&6\\ \hline
 q\text{ strand}&q\to(1,-1)&(1,-1)\to(-1,-1)&(-1,-1)\to p .
\end{array}
\]
The stationary transverse point misses each moving segment. Tilting the moves slightly forward gives a braid whose relative vector turns through a half turn, as the upper strand passes above the lower. The tilt only identifies the braid; the lattice polygon itself, without tilting, is used in the rounding and thickness argument below. Choose this sign as positive and reflect the second transverse coordinate to obtain the inverse. Both blocks have $14+8=22$ unit edges and twelve right angles. Their end collars are straight.

In the three boxes use exponents $u=1+4a_i,4b_j,4c_l$, respectively. For each box fix $N$ equal to its maximum absolute exponent plus two. All its exponents have the parity of $N$. Use $(N+u)/2$ positive blocks followed by $(N-u)/2$ negative blocks. Close the braid by returning each endpoint outside the boxes at its own side, for example extending axially by one at either end, moving out to transverse first coordinate $\pm3$, and returning parallel to the axis. The resulting torus knot is $T(2,1+4(a_i+b_j+c_l))$ up to the sign convention. Its determinant is the absolute exponent, so triviality requires exponent $\pm1$. Only $+1$ is possible in the displayed convention and gives the unknot.

At every corner replace the two incident pieces of length $\rho=1/10$ by a tangent quarter circle of radius $\rho$. These local replacements are disjoint and preserve knot type. Each box now contributes
\[
 N\left[22-12(2-\pi/2)\rho\right]
\]
to the length. The exterior contribution is fixed. The curvature bound is $1/\rho$ and is attained on each arc.

To check nonlocal thickness, assign each point of a rounded arc to the old vertex, at distance at most $\rho$, and each straight point to its old closed unit edge. Disjoint lattice features have distance at least one. Thus points at distance below $2\rho$ must have equal or incident features. Since the polygon is simple, the local subarc connecting them is straight or part of two straight pieces joined by a single quarter turn. Its tangent directions lie in a quadrant of angular width at most $\pi/2$. The chord has strictly positive projection on the starting tangent in the direction of traversal, by integration and continuity. It cannot be doubly normal. The thickness formula gives reach exactly $\rho$. Dilate the whole experiment by $1/\rho$. The length estimate follows since the return lengths grow linearly with the total number of blocks.
\end{proof}

\subsection{A separation with matched success statistics}
Use $F$ for the uniform-weight quantum functional of \cite{CVZ} over $\mathbb C$, and set $P_q=\tfrac32\log F$. We use its additivity under block direct sums, multiplicativity under Kronecker products and the free-support formula. In a basis in which distinct support triples agree in at most one coordinate, $\log F$ is the maximum of the average of the three marginal entropies over laws on that support.

\begin{cor}
For every $n\ge1$ there are two thick closure tests on $5^n$ choices per box, all closures at a single common length, with identical cut ranks and identical per-box success counts up to relabeling. Their $P_q$ values differ by $\tfrac n2\log(125/108)$.
\end{cor}
\begin{proof}
Take the two sets of lists from \cite[Theorem B]{Lattice}:
\[
\begin{array}{c|rr}
 &X&Y\\\hline
 a&(8,9,14,20,19)&(0,1,4,10,11)\\
 b&(27,26,57,58,84)&(2,0,-4,10,12)\\
 c&(-35,-71,-72,-104,-103)&(-2,-1,0,-20,-23).
\end{array}
\]
With indices starting at one, solving for the third entry gives
\[
 \operatorname{supp}X=\{111,221,332,343,454,555\},\qquad
 \operatorname{supp}Y=\{111,222,333,444,555,123\}.
\]
Both supports are free by injectivity of the lists. Each flattening has disjoint nonempty row supports, with sizes $2,1,1,1,1$ in some order. The three successive pairs in $X$ are disjoint blocks. Each has one constant coordinate and two varying coordinates, so its value is $2^{2/3}$. For $Y$ the uniform diagonal law simultaneously maximizes the three marginal entropies. Thus
\[
 F(X)=3\cdot 2^{2/3},\qquad F(Y)=5 .
\]
In the powers every cut rank is $5^n$ and the count $2^j$ occurs $\binom nj4^{n-j}$ times per box. Multiplicativity gives the gap. To realize the powers with three boxes, encode each word by the sum of its digits times successive powers of an integer base larger than three times the largest absolute digit plus one. Reduction modulo the base and induction force the three digits at each position to sum to zero. This also ensures injectivity within a list. Use the same padding budgets in Proposition~\ref{round} for both tests, taking maxima across them.
\end{proof}

\paragraph{What transfers under arithmetic errors.}
The same realization applies to the original two families of \cite[Theorem C]{Lattice}: the block sum of three wires of size $k$, one constant coordinate per wire in cyclic order, and the diagonal of size $2k+1$. Under the equilateral-triangle estimate assumed there, approximating $n$ diagonal copies by a sum of $2^{o(n)}$ restrictions of $m_n$ copies of the wire sum, with the two errors of that theorem, requires
\[
 \liminf_n m_n/n\ \ge\
 \frac{(3/2)\log(2k+1)}{\log k+(3/2)\log 3}.
\]
Indeed the arrays agree entry by entry with those of the lattice theorem, so the admissible tensor approximations are identical. This bound tends to $3/2$ as $k$ grows. It concerns those two particular arrays. The matched-count example above makes no such two-error claim. Neither argument compares the costs of physical isotopies.

\section{Questions for the continuous filtration}
\paragraph{A positive example.}
Does there exist a knot $K$ with $\M(K)>0$? It suffices to certify two global minimizers and a strictly positive barrier between them. For the trefoil, reflection exchanges the two chiral types and hence gives no such pair within one type. For the figure-eight knot, reflection acts on a single ideal stratum. If it exchanges two distinct components, their distance gives a positive lower bound. Amphichirality by itself does not imply this exchange. A numerical pair of local minima would require both a global minimality certificate and a separation argument.

\paragraph{Near-minimizers.}
The same construction on $\Conn(Y_L(K))$ uses distances $\mu-L$. A comparison with the ideal value as $L\downarrow m$ would require control of branches born above the minimum. Proposition~\ref{stab} separates this question into a distance comparison and a uniform small-radius bound. In particular, measuring just the branches that originate at the minimum can miss newly born components.

\paragraph{Discrete and continuous barriers.}
Proposition~\ref{round} preserves the Boolean closure table. It supplies no identification of the length-filtered BFACF graph with a thick-isotopy filtration. A quantitative comparison would require control along entire deformations in both directions. Even a comparison on a finite sample would be useful, since a uniform additive distortion $\delta$ would bound the discrepancy of the optimized integrals by $\delta\log N$ for $N$ labels.

\paragraph{Acknowledgments and status.}
ChatGPT assisted with the mathematical development, proof drafting and preparation of this manuscript. This working draft is intended for mathematical review.

\end{document}